\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{mathrsfs,booktabs,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\allowdisplaybreaks[2]
\providecommand{\Q}{\mathbb Q}
\providecommand{\Z}{\mathbb Z}
\providecommand{\F}{\mathbb F}
\providecommand{\SL}{\mathrm{SL}_2}
\providecommand{\LL}{\mathcal L}
\providecommand{\BH}{\mathcal B}
\providecommand{\hstar}{h_*}
\providecommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\providecommand{\Heck}{\mathcal T}

\providecommand{\fq}{Q_{\rm lat}}

\providecommand{\Dplus}{\operatorname{Im}}
\providecommand{\fsl}{\operatorname{sl}_2}

\title[Fibonacci and Lucas supercongruences]{Fibonacci and Lucas supercongruences with independent truncation digits}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\date{December 25, 2026}
\subjclass[2020]{Primary 11F33, 11B39. Secondary 11F37, 11B65, 11F27}
\keywords{Fibonacci numbers, Lucas numbers, supercongruences, complex multiplication, Millson lift}
\hypersetup{pdftitle={Fibonacci and Lucas supercongruences with independent truncation digits},pdfauthor={Vedran Men{\dj}u\v{s}i\'c and Santiago Pineda Montoya}}
\makeatletter
\let\originalsetauthors\@setauthors
\def\@setauthors{\originalsetauthors
  \begin{center}\small\textit{Research Manuscript}\end{center}}
\makeatother
\begin{document}
\begin{abstract}
We prove two conjectures of Zudilin for truncations weighted by Fibonacci
and Lucas numbers. At each step one may multiply the preceding length
by a fixed odd prime $p$ and subtract an independently chosen digit
between $0$ and $(p-1)/2$. The modulus at step $r$ is $p^{3r}$,
with an additional factor of five for the first sum at $p=5$.
A level-four Hecke recursion expresses the truncation errors through
traces at points with complex multiplication. A contraction of the
Millson lift supplies the integrality needed to propagate these errors.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}

Guillera's mosaic principle \cite[Section 2]{Gm} predicts different quadratic
characters for the rational coordinates of a truncated Ramanujan series
over a multiquadratic field. His Fibonacci and Lucas identities \cite{G}
supply a particularly small example. Zudilin \cite[(5)--(7)]{Z} conjectured
the character congruences for this pair, including arbitrary prime powers
and two distinct truncation lengths. We prove the two congruences together.
The two lengths come from the extreme choices in a larger family in which
the choice may change at every step.

Let $F_0=0$, $F_1=1$, $L_0=2$, $L_1=1$ and let both sequences satisfy
$u_{n+2}=u_{n+1}+u_n$. For $n\ge0$ and a positive integer $K$, put
\begin{equation}\label{f:sums}
\begin{aligned}
 a_n&=\binom{2n}{n}^{\!3},\\
 w_1(n)&=(42n+5)L_{8n}+(1-30n)F_{8n},\\
 w_2(n)&=(1-30n)L_{8n}+(210n+25)F_{8n},\\
 S_j(K)&=\sum_{0\le n<K}a_n\,4096^{-n}w_j(n)\qquad (j=1,2).
\end{aligned}
\end{equation}
The index $K$ is excluded. For an odd prime $p$ let
$e_1=\leg{-5}{p}$ and $e_2=\leg{-1}{p}$, with value zero when $p$
divides the numerator. The denominators of the sums are powers of two.

\subsection{Main results}

\begin{introtheorem}[Independent digits]\label{f:A}
Let $p$ be an odd prime, $k_0\ge1$ an integer and $r\ge1$. Choose integers
\[
 0\le b_i\le (p-1)/2,\qquad k_i=pk_{i-1}-b_i\quad(1\le i\le r).
\]
Then
\[
 S_j(k_r)-pe_j S_j(k_{r-1})\in p^{3r}\Z_p\qquad(j=1,2).
\]
For $p=5$ there is the stronger conclusion
\[
 S_1(k_r)\in 5^{3r+1}\Z_5.
\]
\end{introtheorem}

\begin{introcorollary}[Full and half lengths]\label{f:B}
For each odd prime $p$ define $K_i=p^i$ or $K_i=(p^i+1)/2$ for all $i\ge0$.
For either choice, all integers $r\ge1$ and $j=1,2$,
\[
 S_j(K_r)\equiv pe_j S_j(K_{r-1})\pmod{p^{3r}}.
\]
In particular,
\[
 S_1(p)\equiv10p\leg{-5}{p}\pmod{p^3},\qquad
 S_2(p)\equiv2p\leg{-1}{p}\pmod{p^3}.
\]
\end{introcorollary}

The proofs end in Section~\ref{f:finish}. The method also determines exact
valuations when the character is nonzero and the initial sum is a $p$-adic
unit. Examples in Section~\ref{f:examples} show why the exponent cannot be
increased uniformly for independent digits.

\subsection{The choice of weights and earlier work}
Write $d=\sqrt5$, $\phi=(1+d)/2$. Binet's formulas show term by term that
\begin{equation}\label{f:basis}
 \frac{d w_1(n)-w_2(n)}2
  =\big((30+42d)n+5d-1\big)\phi^{-8n}.
\end{equation}
Indeed the coefficient of $L_{8n}$ in the numerator is
$(30+42d)n+5d-1$, the coefficient of $F_{8n}$ is $-d$ times this,
and $L_{8n}-dF_{8n}=2\phi^{-8n}$. Thus, in the series normalized to
$1/\pi$, the rational and $d$ coordinates of the truncation are
$-S_2(K)/64$ and $S_1(K)/64$. Applying the prediction in
\cite[Section 2]{Gm} to these coordinates gives the first-step characters
and constants for sufficiently large primes. The proof below is independent of this prediction. Formula \eqref{f:basis} also fixes a transcription
issue. The weights in \cite[(3)--(7)]{Z} give $42d$ in this calculation,
whereas the conjugate pair printed in \cite[(1)--(2), v1]{Z} uses $45d$.
We use \eqref{f:sums} throughout.

Our modular parametrization is the level-four case of the framework in
Beukers \cite[Section 9.1]{B}. We derive its normalization below.
The new step needed here is to control a whole sequence of weighted
traces as the conductor grows. The Millson lift of Alfes-Neumann and
Schwagenscheidt \cite{AS} supplies the trace formula. McGraw's integral
basis theorem \cite{M} supplies bounded denominators. We show how to
contract the odd primary parts before any reduction and prove integrality
even at primes dividing the discriminant. No splitting hypothesis is made
on $p$.

A related congruence for Fourier coefficients occurs in P.~Zhang
\cite[Theorem~7]{PZhang}. For the normalized meromorphic form
$G_{4,D}^{(2)}$ at a fundamental CM discriminant $D$ of class number one,
and $p\nmid D$, it reads
\[
 a_{np^\ell}\equiv p\leg{D}{p}a_{np^{\ell-1}}\pmod{p^{3\ell}}
 \qquad(n,\ell\ge1).
\]
See also \cite[Theorem~6.1]{PZhang} for the more general trace setting.
The analogy at full lengths concerns the multiplier and the modulus.
Here the input varies with the truncation digits, and the two
characters arise from different markings of the same CM discriminant.

\section{Proof strategy and dependencies}\label{f:strategy}

A truncation gives a weight $-2$ modular form. A scaled Hecke operator
compares successive truncations up to an explicit multiple of $p^{3i}$.
A differential operator converts the recursion to one on values at
points with complex multiplication (CM). We identify its initial cycle
and compute how prime-index sublattices propagate the cycle. A coefficient
of the contracted lift gives the missing power of $p$ for every error
term inserted at an earlier step.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,
  every node/.style={align=center,font=\footnotesize},
  fstep/.style={draw,rounded corners=2pt,minimum height=.81cm,text width=3.35cm,inner sep=3pt},
  ext/.style={fstep,draw=citeblue,dashed},
  main/.style={fstep,very thick,fill=black!5},
  arr/.style={-{Stealth[length=1.6mm]},thin}]
\node[ext] (theta) at (0,0) {Theta identities \cite{DLMF}};
\node[fstep] (par) at (0,-1.25) {Parametrization\\Lemma \ref{f:params}};
\node[fstep] (hecke) at (-2.25,-2.58) {Hecke errors\\Lemma \ref{f:hecke}};
\node[fstep] (mod) at (2.25,-2.58) {Modular equations\\Lemma \ref{f:mod}};
\node[fstep] (cm) at (2.25,-3.88) {CM values\\Lemma \ref{f:cm}};
\node[fstep] (cycles) at (-2.25,-3.88) {Marked forms\\Lemma \ref{f:marked}};
\node[fstep] (recur) at (-2.25,-5.18) {Cycle recursion\\Lemma \ref{f:cyc}};
\node[fstep] (seed) at (2.25,-5.18) {Initial trace\\Lemma \ref{f:seed}};
\node[fstep] (prop) at (0,-6.48) {Propagation\\Proposition \ref{f:prop}};
\node[ext] (as) at (6.67,0) {Millson lift \cite{AS}};
\node[fstep] (weil) at (6.67,-1.25) {Local contraction\\Lemma \ref{f:weil}};
\node[fstep] (pp) at (6.67,-2.58) {Descent and poles\\Lemma \ref{f:poles}};
\node[ext] (mc) at (6.67,-3.88) {Integral basis \cite{M}};
\node[fstep] (int) at (6.67,-5.18) {Integral coefficients\\Lemma \ref{f:int}};
\node[fstep] (coef) at (6.67,-6.48) {Trace coefficient\\Proposition \ref{f:coef}};
\node[main] (A) at (3.33,-7.85) {Theorem \ref{f:A}};
\node[main] (B) at (3.33,-9.05) {Corollary \ref{f:B}};
\foreach \a/\b in {theta/par,par/hecke,par/mod,mod/cm,cm/seed,cycles/recur,
recur/prop,seed/prop,as/weil,weil/pp,mc/int,int/coef,prop/A,coef/A,A/B}
\draw[arr] (\a)--(\b);
\draw[arr] (cycles)--(seed);
\draw[arr] (hecke.west)--++(-.32,0) |- (prop.west);
\draw[arr] (pp.east)--++(.28,0) |- (int.east);
\draw[arr] (par.east)--(4.43,-1.25) |- (pp.west);
\end{tikzpicture}
\end{center}
Dashed boxes are external results. Shaded boxes are the main conclusions.
The coefficient computation also uses the marked forms of
Lemma~\ref{f:marked}, the positive part of \cite[Theorem 5.1]{AS} and
the descent in Lemma~\ref{f:poles}. The diagram separates these inputs
from the propagation of the truncation errors.

\section{Level four and the Hecke recursion}\label{f:level}

Use the slash action
$(f|_k M)(\tau)=\det(M)^{k/2}(c\tau+d)^{-k}f(M\tau)$
for $M=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$ of positive
determinant and integral even $k$. With $z=2\tau$, $q=\exp(2\pi i\tau)$,
let $\theta_j(z)$ denote the Jacobi theta constants of nome $\exp(\pi i z)$.
Write
\[
 x=\lambda(z)=\theta_2(z)^4/\theta_3(z)^4,\quad
 G=\theta_3(z)^4,\quad h=x(1-x)/16,\quad s=1-2x,\quad D=q\,d/dq.
\]

\begin{lemma}[Parametrization and cusps]\label{f:params}
The function $h$ is a coordinate on $X_0(4)/\langle W_4\rangle$,
where $W_4\tau=-1/(4\tau)$. Its only pole on $X_0(4)$ is double at $1/2$.
The weight two form $G$ has Fricke sign $-1$ and only one zero, simple at
$1/2$. At infinity
\[
 h=q+O(q^2),\quad h,G\in\Z[[q]],\qquad
 D\log h=sG,\qquad G=\sum_{n\ge0}a_n h^n .
\]
For $n\ge0$, the negative Fourier coefficients of $h^n/G$ at each cusp
are integral at every odd prime.
\end{lemma}

\begin{proof}
Conjugating $\Gamma_0(4)$ by $\operatorname{diag}(2,1)$ gives $\Gamma(2)$.
The theta transformations and products in
\cite[Sections 20.4, 20.5 and 20.7]{DLMF} give
$\theta_3^4=\theta_2^4+\theta_4^4$ and nonvanishing of the three constants
in the upper half-plane. Under $z\mapsto-1/z$ the fourth powers transform
in weight two by exchanging $\theta_2^4,\theta_4^4$ and fixing
$\theta_3^4$, all with a minus sign. Under $z\mapsto z+1$ the latter two
are exchanged and $\theta_2^4$ changes sign. Thus the fourth powers are
forms on $\Gamma(2)$, generated modulo sign by the square of translation
and its conjugate under inversion. In the $\tau$ variable $W_4$ exchanges
$x$ and $1-x$ and gives $G|_2 W_4=-G$.

The cusps are $\infty,0,1/2$, corresponding in the $z$ variable to the
three lines modulo two. The expansions
\[
 \theta_2(z)=2q^{1/4}\sum_{j\ge0}q^{j(j+1)},\qquad
 \theta_3(z)=1+2\sum_{j\ge1}q^{j^2},\quad
 \theta_4(z)=1+2\sum_{j\ge1}(-1)^j q^{j^2}
\]
give the integrality at infinity and $x=16q+O(q^2)$. Fricke gives
$x=1$ at zero and nonvanishing of $G$ there. At $1/2$ use
$\gamma=\left(\begin{smallmatrix}1&0\\2&1\end{smallmatrix}\right)$
of cusp width one. In the $z$ variable this acts as $z/(z+1)$, inversion
followed by inverse translation and inversion. With
$A=\theta_2(z)^4$, $B=\theta_3(z)^4$, $C=\theta_4(z)^4$, this gives
$x|_0\gamma=1/x$, $G|_2\gamma=A$ and
\begin{equation}\label{f:cusp}
 (h^n/G)|_{-2}\gamma
 =\frac{(-1)^n(BC)^n}{16^n A^{2n+1}}
 \in 2^{-12n-4}q^{-2n-1}\Z[[q]].
\end{equation}
Thus $x$ has precisely one simple pole and is a coordinate. The fixed
field of $x\mapsto1-x$ is generated by $h$. The orders of $h,G$ follow
from $A=16q+O(q^2)$. Integral changes of cusp representative multiply
coefficients by roots of unity. This proves the assertions about poles.

The ratio $Dx/(x(1-x)G)$ is a modular function. At the two zeros of
$x(1-x)$ the derivative has at least the same order, and at the pole the
simple poles of numerator and denominator cancel. Hence it is constant
and the expansion at infinity gives one. This proves $D\log h=sG$.

For completeness, we verify the series normalization intrinsically.
For the inverse $z=z(x)$, write
$\{z,x\}=z'''/z'-3(z''/z')^2/2$. This is single-valued because continuation
acts by fractional linear maps. The group $\Gamma(2)$ modulo sign has no
elliptic points. Indeed its trace is even, while trace zero would force
the determinant to be $-1$ modulo four. Thus the inverse has no interior
branch points. At each cusp in a local coordinate $u$ vanishing there,
the inverse up to a fractional linear map is a constant times
$\log u$ plus a holomorphic term. Hence the leading term of its Schwarzian
is $1/(2u^2)$. At infinity use $u=1/x$ and the chain rule for the Schwarzian.
Partial fractions with the prescribed term $1/(2x^2)$ at infinity give
\[
 \{z,x\}=\frac{1}{2x^2}+\frac{1}{2(1-x)^2}
                +\frac{1}{2x(1-x)}.
\]
Twice differentiating $v=(z')^{-1/2}$ gives
$v''+\{z,x\}v/2=0$. Since $v^2=\pi i\,x(1-x)G$,
substitution of $v=\sqrt{\pi i\,x(1-x)}\,u$, $u=\theta_3(z)^2$,
gives $x(1-x)u''+(1-2x)u'-u/4=0$. Regarding $u$ now as a function of $h$
near zero and using $dh/dx=s/16$ gives
\[
 h(1-64h)u''+(1-96h)u'-4u=0.
\]
For $u''+P u'+R u=0$ the product $G=u^2$ satisfies
$G'''+3PG''+(P'+4R+2P^2)G'+(2R'+4PR)G=0$, by eliminating $u''$
and $(u')^2$ from its derivatives. Inserting
$P=(1-96h)/(h(1-64h))$, $R=-4/(h(1-64h))$ yields
\[
 \big(\vartheta^3-8h(2\vartheta+1)^3\big)G=0,\qquad
 \vartheta=h\,d/dh.
\]
The initial coefficient is one and the ratio of consecutive coefficients
is $8(2n+1)^3/(n+1)^3$. These characterize $a_n$.
\end{proof}

\subsection{Comparing two truncations}

For $k\ge1$ define
\[
 f_k(h)=\sum_{n=0}^{k-1}a_nh^n,\qquad V_k=f_k/G,\qquad
 U_p\left(\sum_n u_n q^n\right)=\sum_n u_{pn}q^n.
\]
For functions of weight $-2$ set
\[
 \Heck f=f(p\tau)+p^2\sum_{b=0}^{p-1} f((\tau+b)/p)
        =f(q^p)+p^3 U_pf .
\]
Here the last expression denotes the Fourier expansion at infinity.

Compare P.~Zhang \cite[Lemma~6.5 and Proposition~6.6]{PZhang}:
at $s=2$ the Hecke recursion there also has coefficient $p^3$
on the preceding term, with a minus sign. There the principal parts
are prescribed before applying the Shimura lift. Here we must bound
the error at each change of truncation in weight $-2$.

\begin{lemma}[Integral Hecke errors]\label{f:hecke}
Let the digits and lengths be as in Theorem~\ref{f:A}.
With $H_0=f_{k_0}$ there are polynomials $H_i\in\Z[h]$ for $1\le i\le r$
satisfying
\begin{equation}\label{f:errors}
 f_{k_i}=G\Heck V_{k_{i-1}}-p^3 f_{k_{i-2}}+p^{3i}H_i ,
\end{equation}
where the term indexed by $i-2$ is omitted for $i=1$.
\end{lemma}
\begin{proof}
Write $A_\infty=\operatorname{diag}(p,1)$,
$A_b=\left(\begin{smallmatrix}1&b\\0&p\end{smallmatrix}\right)$.
Then $\Heck f=p\sum_A f|_{-2}A$. Right multiplication by
$\gamma\in\Gamma_0(4)$ permutes these representatives up to left
multiplication in $\Gamma_0(4)$. Indeed their row lattices give all
$p+1$ index-$p$ sublattices. The change of row basis has determinant one
and is upper triangular modulo four because all matrices involved are
invertible and upper triangular there. Also $A_\infty W_4=W_4A_0$ and
$A_0 W_4=W_4A_\infty$ using the matrix
$\left(\begin{smallmatrix}0&-1\\4&0\end{smallmatrix}\right)$.
For $b\ne0$ choose $c$ with $4bc\equiv-1\bmod p$. Then
\[
 (A_b W_4)(W_4 A_c)^{-1}
   =\begin{pmatrix}(4bc+1)/p&b\\4c&p\end{pmatrix}\in\Gamma_0(4).
\]
This proves commutation with Fricke, so $C_k=G\Heck V_k$ is a function
of $h$.

The representative of a cusp with primitive first column $(a,c)^t$ has
cusp class determined by $\gcd(c,4)$. Acting by $A$ multiplies the lower
entry by $1$ or $p$, and removing the common content divides it by
$1$ or $p$. Consequently poles can arise only at $1/2$. There the first
columns become $(p,2)^t$ and $(1+2b,2p)^t$. Exactly one has content $p$.
Factoring off a unimodular cusp matrix leaves an upper triangular matrix
of diagonal $(g,p/g)$ with $g$ the content, so the order is multiplied
by $g^2/p$. At $1/2$ the original pole order of $V_k$ is $2k-1$ by
\eqref{f:cusp}, since $a_{k-1}\ne0$. The largest pole occurs once.
Multiplication by $G$ lowers the pole order by one. Thus
\[
 C_k\in\Z[h],\qquad \deg C_k=(p(2k-1)-1)/2=pk-(p+1)/2.
\]
Indeed the absence of finite poles first gives a polynomial over $\mathbb C$.
Its expansion in $q$ is integral because $G$ is an integral unit.
Successive subtraction of multiples of $h^u=q^u+O(q^{u+1})$ gives
integrality of each coefficient.

Let $E_i=V_{k_i}(q)-V_{k_{i-1}}(q^p)$ and
$P_i=f_{k_i}+p^3f_{k_{i-2}}-C_{k_{i-1}}$, with the same omission as
above. Since $V_k=1+O(q^k)$ and $k_i\le pk_{i-1}$,
$E_i=O(q^{k_i})$. The lower bound $k_i\ge pk_{i-1}-(p-1)/2$
gives $\deg C_{k_{i-1}}\le k_i-1$ even at equality. Also
$k_i>k_{i-1}$, so $\deg P_i<k_i$. Direct expansion gives
\[
 P_1/G=E_1-p^3 U_pV_{k_0},\qquad
 P_i/G=E_i-p^3 U_pE_{i-1}\quad(i\ge2),
\]
using $U_p V(q^p)=V(q)$. At $i=1$ the second term is in
$p^3\Z[[q]]$. For $i>1$, inductively
$E_{i-1}\in p^{3(i-1)}\Z[[q]]$, so the second term is in $p^{3i}\Z[[q]]$.
The first $k_i$ coefficients of $P_i$ therefore vanish modulo $p^{3i}$.
The triangular subtraction just used shows that $H_i=P_i/p^{3i}$ is
integral. Dividing back by $G$ proves $E_i\in p^{3i}\Z[[q]]$ in all
degrees and completes the induction.
\end{proof}

\section{Two singular values and their derivatives}\label{f:singular}

We need both a modular function and a weight-corrected derivative at
two CM arguments. We first verify the two modular equations used for
these evaluations. The verification below takes place on compact
modular curves, so the finite computation has a proved stopping bound.

\begin{lemma}[Modular equations]\label{f:mod}
Set $a=\lambda(z)$, $b=\lambda(D_0z)$, $R=ab$, $S=(1-a)(1-b)$.
For $z$ on the positive imaginary axis with positive real radicals,
\[
 \begin{array}{ll}
 R^{1/4}+S^{1/4}=1 & (D_0=3),\\[2pt]
 \sqrt R+\sqrt S+2^{5/3}(RS)^{1/6}=1 & (D_0=5).
 \end{array}
\]
The identities hold on a neighborhood of each such point with the
branches continued from the axis.
\end{lemma}
\begin{proof}
On the compact curve of $\Gamma(2)\cap\Gamma_0(D_0)$ the two functions
$a,b$ have degree $D_0+1$. For $a$ the degree is the index in $\Gamma(2)$
by Lemma~\ref{f:params}. Reduction modulo $D_0$ is onto by the Chinese
remainder theorem and elementary matrices, and the stabilizer of a line
has index $D_0+1$. For $b$ conjugation by $\operatorname{diag}(D_0,1)$
interchanges divisibility of the lower left and upper right entries.
A polynomial of total degree $t$ in $R,S$ has pole divisor bounded by
$t$ times the sum of the pole divisors of $a,b$, of degree $2t(D_0+1)$.

Use $Q=\exp(\pi i z)$, a parameter of width two at infinity.
For degree three let $A^4=R$, $A=4Q+\cdots$. Form
\[
 \prod_{\xi^4=1}\big((1-\xi A)^4-S\big).
\]
Only powers of $A$ divisible by four survive and the coefficient of
$S^j$ has degree at most $4(4-j)$ in $A$. The resulting polynomial in
$R,S$ has pole degree at most 32. The $\xi=1$ factor vanishes through
degree 32 by the recurrence below. Since every other factor is regular
there, the product has more zeros than poles unless it vanishes
identically. The remaining three factors have nonzero linear term
$16(1-\xi)Q$, so $(1-A)^4=S$.

For degree five put $A=\sqrt R=16Q^3+\cdots$, $B=\sqrt S=1-8Q+\cdots$.
The expression
\[
 \prod_{\epsilon,\eta\in\{\pm1\}}
 \big((1-\epsilon A-\eta B)^3-32\epsilon\eta AB\big)
\]
has only even powers in each argument and total degree at most twelve
before squaring is eliminated. Its pole degree is thus at most 72.
For $\eta=-1$ the constant term is eight. For $\eta=1,\epsilon=-1$
the leading term is $1024Q^3$. The $(1,1)$ factor vanishes through
degree 72, so the same divisor argument gives $(1-A-B)^3=32AB$.

Here are explicit finite recurrences for the two vanishing tests.
All products use $[Q^j](UV)=\sum_{i=0}^j U_iV_{j-i}$ modulo $Q^{81}$.
For $t=1,D_0$ compute
\[
 \lambda(tz)=16Q^t
 \left(\sum_{i=0}^{8}Q^{ti(i+1)}\right)^4
 \left(1+2\sum_{i=1}^{8}Q^{ti^2}\right)^{-4}.
\]
Terms omitted from the first sum already have exponent at least $90$.
For a unit $V$ of constant coefficient one use
$(1/V)_0=1$, $(1/V)_j=-\sum_{i=1}^j V_i(1/V)_{j-i}$. For a root
$Y^d=V$ with leading term $cQ^s$, start $Y=cQ^s$ and assign in order
\[
 Y_{s+j}=\frac{V_{ds+j}-[Q^{ds+j}]Y^d}{dc^{d-1}},
       \qquad 1\le j\le 80-ds,
\]
taking unknown coefficients as zero on the right. The test consists of
the following integer sums of absolute values, with $T$ the expression
in the middle column.
\[
\begin{array}{c|l|c|c}
 D_0 & T & B_0 & \sum_{j=0}^{B_0}|[Q^j]T|\\ \hline
 3 & (1-A)^4-S &32&0\\
 5 & (1-A-B)^3-32AB &72&0
\end{array}
\]
The precision loss $(d-1)s$ is at most three. These operations are
also implemented in \texttt{modular.py}. The positive branches near
infinity continue along the full axis because $0<\lambda(iy)<1$ for
$y>0$ by the theta products. The first identity takes the fourth root
positive near infinity, and the second takes the positive cube root.
\end{proof}

For weight $-2$ set $\delta=D+1/(2\pi\Dplus\tau)$, where $D$ on
smooth functions means $(2\pi i)^{-1}\partial_\tau$. Put
\[
 \tau_1=i\sqrt{15}/2,\quad \tau_2=i\sqrt{15}/6,\quad z_j=2\tau_j,
 \qquad \alpha_j=\delta(1/G)(\tau_j).
\]

\begin{lemma}[The CM data]\label{f:cm}
Writing $s_j=s(\tau_j)$ and $h_j=h(\tau_j)$, we have, with upper signs
for $j=1$,
\[
 s_{1,2}=\frac{\sqrt3(7\pm d)}{16},\qquad
 h_{1,2}=\frac{\phi^{\mp8}}{4096},\qquad
 \alpha_{1,2}=\frac{5\mp1/d}{32\sqrt3}.
\]
\end{lemma}
\begin{proof}
Let $x=\lambda(z_1)$, $y=\lambda(z_2)$.
Since $\lambda(i)=1/2$ and
$d\lambda(iv)/dv=-\pi\lambda(iv)(1-\lambda(iv))\theta_3(iv)^4<0$,
we have $0<x<y<1/2$. Apply Lemma~\ref{f:mod} to
$z_1=3z_2$ and $z_2=5(-1/z_1)$ with $\lambda(-1/z_1)=1-x$.
Writing $u=(xy(1-x)(1-y))^{1/4}$ gives
\[
 (xy)^{1/4}+((1-x)(1-y))^{1/4}=1,\qquad
 \sqrt{(1-x)y}+\sqrt{x(1-y)}+2^{5/3}u^{2/3}=1.
\]
The fourth roots have sum one and product $u$, so the sum of their
fourth powers is $1-4u+2u^2$. Consequently the square of the sum
of the two square roots is $1-(1-4u+2u^2)+2u^2=4u$. The strictly
increasing function $2\sqrt u+2^{5/3}u^{2/3}$ takes the value one
at $u=1/16$. The fourth roots in order are then
$A_-=(2-\sqrt3)/4$, $A_+=(2+\sqrt3)/4$, and the square roots are
$C_+=(4+\sqrt{15})/16$, $C_-=(4-\sqrt{15})/16$ since their
product is $u^2$. From $x=A_-^4+C_-^2$, $y=A_-^4+C_+^2$ we get
the displayed $s_j$. Finally $h_j=(1-s_j^2)/64$ and
$\phi^{\pm8}=(47\pm21d)/2$ give the $h_j$.

To differentiate the modular equations, write $A(z)=\delta(1/G)(z/2)$,
$g(z)=\theta_3(z)^4$ and $D_z=(\pi i)^{-1}d/dz$.
For a real fractional linear map $M$ of positive determinant put
$a=\lambda(z)$, $b=\lambda(Mz)$. On a relation $F(a,b)=0$ use subscripts
$a,b$ for the operators $a(1-a)\partial_a,b(1-b)\partial_b$, respectively.
Since $D_z a=a(1-a)g(z)$, implicit differentiation along the curve
first gives
\[
 R=-F_a/F_b=M'(z)g(Mz)/g(z).
\]
Another derivative gives
\begin{equation}\label{f:diff}
 \frac{D_z\log R}{g(z)}
 =\frac{F_{aa}+2RF_{ab}+R^2F_{bb}}{F_a}
 =A(z)-R A(Mz).
\end{equation}
For the last equality use
\[
 A(z)=\frac{-D_z\log g(z)+1/(\pi\Dplus z)}{g(z)},\qquad
 D_z\log M'+\frac{M'}{\pi\Dplus Mz}=\frac1{\pi\Dplus z}.
\]
The latter identity follows by writing the lower row of $M$ as
$(c_0,d_0)$ and substituting
$M'=\det M/(c_0z+d_0)^2$ and
$\Dplus Mz=(\det M)\Dplus z/|c_0z+d_0|^2$.

We include the algebra needed to reproduce the substitution into
\eqref{f:diff}. In each row $Z$ denotes the value of one nonconstant
monomial of $F$, and $(r,s,t,v)$ are its exponents in $a,1-a,b,1-b$.
Both equations have constant term $-1$.
\[
\begin{array}{c|c|c|cccc}
 Mz &(a,b)&Z&r&s&t&v\\ \hline
 3z &(y,x)&A_-&1/4&0&1/4&0\\
    &(y,x)&A_+&0&1/4&0&1/4\\ \hline
 -5/z &(x,y)&C_+&0&1/2&1/2&0\\
      &(x,y)&C_-&1/2&0&0&1/2\\
      &(x,y)&1/2&1/6&1/6&1/6&1/6
\end{array}
\]
In the second equation the first argument has already been complemented.
For each row set $l=r-(r+s)a$, $n=t-(t+v)b$. The contributions to
$F_a,F_b$ are $Zl,Zn$ and the contribution to the numerator in
\eqref{f:diff} is
\[
 Z\big((l+Rn)^2-(r+s)a(1-a)-R^2(t+v)b(1-b)\big).
\]
Summing the rows and reducing $d^2=5$ and $(\sqrt3)^2=3$ gives
\[
 \begin{array}{c|cc}
 Mz & R & A(z)-RA(Mz)\\\hline
 3z &(3+d)/2&-(\sqrt{15}+\sqrt3)/48\\
 -5/z &(d-3)/2&\sqrt3/8-\sqrt{15}/40
 \end{array}
\]
The divisions are legitimate. In the first pair of rows,
$4F_a=A_--y$ and $4F_b=A_--x$ have opposite signs.
In the second, $F_a=(C_--x/2)/2+(1-2x)/12$ and
$F_b=(C_+-y/2)/2+(1-2y)/12$ are positive by the displayed values.
Writing the two rightmost entries as $U_3,U_5$, respectively, gives
$\alpha_2-R_3\alpha_1=U_3$, $\alpha_1-R_5\alpha_2=U_5$.
Since $R_3R_5=-1$,
$2\alpha_1=U_5+R_5 U_3$ and $2\alpha_2=U_3+R_3 U_5$.
These give the stated constants.
\end{proof}

\section{Marked quadratic forms and Hecke orbits}\label{f:forms}

For the rest of the proof choose a row of the table
\begin{equation}\label{f:dict}
\begin{array}{c|c|r|c|c}
 j &m&\kappa_j&d_m=15/m&e_j\\\hline
 1 &3&-16\sqrt3&5&(-5/p)\\
 2 &15&16\sqrt{15}&1&(-1/p)
\end{array}
\end{equation}
For $i\ge0$ let $D_i=-240p^{2i}$. A positive definite integral binary
quadratic form $Q=[a,b,c]$ means $Q(X,Y)=aX^2+bXY+cY^2$. Its
discriminant is $b^2-4ac$ and, at discriminant $D_i$, write
$\tau_Q=(-b+i_{\mathbb C}\sqrt{|D_i|})/(2a)$, with
$i_{\mathbb C}=\sqrt{-1}$ to distinguish it from the depth. The content
is $\gcd(a,b,c)$, and primitivity at a prime means that the prime does
not divide the content.

\begin{lemma}[Marking and genus character]\label{f:marked}
Each $\SL(\Z)$-class of discriminant $D_i$ primitive at two has a unique
$\Gamma_0(4)$-class with
\begin{equation}\label{f:mark}
 4\mid a,\qquad 8\mid b,\qquad 2\nmid c.
\end{equation}
If the form is also primitive at the primes dividing $m$, then for
any represented positive value $v$ prime to $4m$,
\[
 \eta_m(Q):=\leg{-4}{c}\prod_{\ell\mid m}\leg{v}{\ell}
      =\leg{4m}{v}.
\]
Here symbols of odd composite denominator are Jacobi symbols. The product
runs over prime divisors, and the sign is independent of the choice of $v$.
\end{lemma}
\begin{proof}
Choosing a first basis line modulo four amounts to a coset modulo
$\Gamma_0(4)$, its stabilizer. The discriminant forces $b$ even.
Modulo two the form is a nonzero square, so the desired first vector
must lie in its kernel. With that choice $a$ is even, $c$ odd.
Then $b^2=D_i+4ac$ is divisible by eight, giving $4\mid b$, and
$16\mid D_i$ now gives $4\mid a$. The two lifts of the kernel line
modulo four differ by adding twice the second vector to the first,
which changes the middle coefficient by $4c$. This gives exactly one
choice with $8\mid b$. A further change of basis
$\left(\begin{smallmatrix}u&v\\w&t\end{smallmatrix}\right)\in\Gamma_0(4)$
preserves the marking because the new middle coefficient is
$2auv+b(ut+vw)+2cwt$ and the last coefficient remains odd.
This proves uniqueness also in the presence of different basis choices.

An odd value represented by a marked form is congruent to $c$ modulo
four. At each $\ell\mid m$ the discriminant vanishes and the form is
nonzero, so it is a unit times the square of a linear form over
$\F_\ell$. All its nonzero values have the same quadratic character.
Vectors attaining units at the prescribed primes can be combined by
the Chinese remainder theorem. Finally $m\equiv3\bmod4$ gives
$(m/v)=(-4/v)(v/m)$ by quadratic reciprocity.
\end{proof}

Let $Z_i$ denote the formal sum of points on $X_0(4)$, over the marked
classes of Lemma~\ref{f:marked} primitive at $2m$, with sign $\eta_m$.
Other content is permitted. Write $Y_m=Z_0$. For a finite cycle $Z$
and a function $B$ on its support, $\langle Z,B\rangle$ denotes the
sum of evaluations with the prescribed multiplicities.

\begin{lemma}[Initial trace]\label{f:seed}
For $H\in\Z[h]$ let $\BH_H=\delta(H/G)$. For every $k\ge1$,
\begin{equation}\label{f:seed-eq}
 S_j(k)=\kappa_j\langle Y_m,\BH_{f_k}\rangle .
\end{equation}
\end{lemma}
\begin{proof}
The only possible odd prime divisor of a content at depth zero would
have square dividing $15$, which is impossible. We enumerate the reduced
forms using $|b|\le a\le c$ and $b\ge0$ in case of equality.
For clarity, these are the inequalities of the usual fundamental domain
$|\Re\tau|\le1/2$, $|\tau|\ge1$, with left boundary preferred.
Translation and inversion move a point to this domain by maximizing its
imaginary part and then translating. The maximum exists since the
possible denominators $|c\tau+d|^2$ form a discrete set. In the interior
$|c\tau+d|>1$ for every coprime pair with $c\ne0$ by the inequalities,
giving uniqueness there. Every surviving point here is interior.
We have $1\le a\le\sqrt{240/3}$, $b$ even and
$c=(240+b^2)/(4a)$. Keeping integral $c\ge a$ with content one gives
the following list. A column of represented values makes the signs
checkable.
\[
\begin{array}{c|c|r|rr|c}
 \text{reduced}&\text{marked}&v&m=3&m=15&\text{point}\\\hline
 {}[1,0,60]&[60,0,1]&1&+&+& W_4\tau_1\\
 {}[3,0,20]&[20,0,3]&23&+&-& W_4\tau_2\\
 {}[4,0,15]&[4,0,15]&19&-&-&\tau_1\\
 {}[5,0,12]&[12,0,5]&17&-&+&\tau_2
\end{array}
\]
Applying the chain rule and using the imaginary part of $M\tau$ gives
\[
 \delta(F|_{-2}M)=(\delta F)|_0M,\qquad
 \Dplus M\tau=\det(M)\Dplus\tau/|c\tau+d|^2.
\]
Thus $\BH_H$ changes
sign under Fricke. Lemmas~\ref{f:params} and~\ref{f:cm} give
\[
 \BH_H(\tau_l)=\alpha_l H(h_l)+s_l h_lH'(h_l).
\]
The two traces are respectively
$-2(\BH_H(\tau_1)+\BH_H(\tau_2))$ and
$2(\BH_H(\tau_2)-\BH_H(\tau_1))$. For $\sigma=-1,+1$ corresponding
to $l=1,2$ we have
\[
 32\sqrt3(\alpha_l+n s_l)
  =(42n+5)+\sigma(1-30n)/d .
\]
For $H=h^n$ the first scaled trace is the sum over $\sigma$ of this
expression times $\phi^{8\sigma n}4096^{-n}$. For the second scaled
trace there is an additional $\sigma d$. Using
$L_{8n}=\phi^{8n}+\phi^{-8n}$ and
$dF_{8n}=\phi^{8n}-\phi^{-8n}$ gives precisely the two weights in
\eqref{f:sums}. Linearity proves \eqref{f:seed-eq}.
\end{proof}

\subsection{Including the imprimitive forms}

Let $\LL$ act on weight zero functions by summing over $p\tau$ and
$(\tau+u)/p$, $0\le u<p$, with multiplicity. Its action on cycles
is the transpose for evaluation. Define
\[
 M_{-1}=0,\quad M_0=1,\qquad
 M_i=\LL M_{i-1}-pM_{i-2}\quad(i\ge1).
\]

\begin{lemma}[Cycle recursion]\label{f:cyc}
For every odd prime, either row of \eqref{f:dict} and $i\ge0$,
\begin{equation}\label{f:cyc-eq}
 Z_i=(M_i-e_jM_{i-1})Y_m .
\end{equation}
\end{lemma}
\begin{proof}
Let $P_i$ denote the primitive part of the cycle $Z_i$ in this proof.
Restrict a primitive form to an index-$p$ sublattice and divide by
the content. The restrictions before division are
\[
 [a,pb,p^2c],\qquad
 [p^2a,p(b-2au),au^2-bu+c]\quad(0\le u<p).
\]
They have the indicated $p+1$ neighboring points. The substitutions are
$(X,pY)$ and $(pX-uY,Y)$, which exhaust the lines modulo $p$.
All are invertible at primes different from $p$ and preserve the marking
at two. Reversing a sublattice inclusion $\Lambda'\subset\Lambda$
uses $p\Lambda\subset\Lambda'$. Its composite with the original operation
restricts to $p\Lambda$, hence recovers the form after dividing out the
scalar. This pairs directed edges with their reverses, also when several
edges have the same endpoints. There is no stabilizer correction.
An integral proper automorphism modulo sign fixing the CM point would be
elliptic with trace $0,\pm1$, forcing its field to be $\Q(i_{\mathbb C})$
or $\Q(\sqrt{-3})$, whereas all our points have field $\Q(\sqrt{-15})$.

At $p$, primitivity gives a vector of unit value. Completing the square
diagonalizes the form over $\Z_p$ as
$\langle u,vp^{2i+\delta_p}\rangle$, with units $u,v$ and
$\delta_p=v_p(15)$. A nonisotropic line gives a primitive restriction of
discriminant $D_{i+1}$. We call this a step down. At $i>0$ the unique
isotropic line has restriction
$\langle p^2u,vp^{2i+\delta_p}\rangle$, of content $p^2$, giving depth
$i-1$ after division. At $i=0$ the number of isotropic lines is
$1+\chi$, $\chi=(-15/p)$. Indeed a nonsingular binary quadratic form
has two such lines for square discriminant and none otherwise, and in
the rank-one case there is just its kernel. These restrictions have
content divisible by $p$ but not $p^2$ since their discriminant valuation
is $2+\delta_p<4$. Division by $p$ thus gives horizontal edges.

Every step down preserves the sign, since a represented unit of the
restriction is represented by the parent. By reversal the same holds
for a step up. Suppose first $p\nmid m$, and put $\epsilon=(4m/p)$.
On a horizontal edge dividing a value by $p$ changes the sign by
$\epsilon$ by Lemma~\ref{f:marked}. Count incoming edges by reversing
the outgoing edges at a target. Each positive-depth target has one
parent. The number of children of a depth-zero target is $p-\chi$,
and a deeper target has $p$ children. Hence
\[
 \begin{aligned}
  \LL P_0&=(1+\chi)\epsilon P_0+P_1,\\
  \LL P_1&=(p-\chi)P_0+P_2,\\
  \LL P_i&=pP_{i-1}+P_{i+1}\qquad(i\ge2).
 \end{aligned}
\]
Only $p$ can divide the content, because $D_i$ has no other odd square
divisor and primitivity at two is imposed. Multiplication by $p^{i-a}$
identifies the primitive forms at depth $a$ with those at depth $i$
of that content, preserving the point and multiplying the sign by
$\epsilon^{i-a}$. Thus with formal variable $T$,
\[
 \begin{aligned}
 (1-\LL T+pT^2)\sum_{i\ge0}P_iT^i
   &=(1-\epsilon T)(1-\chi\epsilon T)Y_m,\\
 \sum_{i\ge0}Z_iT^i&=\frac{\sum_{i\ge0}P_iT^i}{1-\epsilon T}.
 \end{aligned}
\]
In the first line the coefficient of $T^2$ is $\chi Y_m$ by the second
recursion. We have $\chi\epsilon=(-60m/p)=e_j$ for $p\nmid m$, including
$p=5,m=3$ when both sides vanish. This proves \eqref{f:cyc-eq} in this case.

If $p\mid m$ then $Z_i=P_i$ and $\chi=0$. In the depth-zero table, for
$p=3$ the horizontal edges exchange rows $1,2$ and rows $3,4$. For
$p=5$ they exchange $1,4$ and $2,3$. Indeed on a diagonal representative
they replace $[a,0,c]$ by $[pa,0,c/p]$ if $p\mid c$, and by
$[a/p,0,pc]$ if $p\mid a$. The sign ratios are $+1$ at $(p,m)=(3,3)$,
$-1$ at $(3,15)$ and $+1$ at $(5,15)$, precisely $e_j$.
Thus $\LL P_0=e_j P_0+P_1$ and $\LL P_i=pP_{i-1}+P_{i+1}$ for
$i\ge1$. The generating series now satisfies
$(1-\LL T+pT^2)\sum_i Z_iT^i=(1-e_jT)Y_m$, as required.
\end{proof}

\begin{proposition}[Propagation of each error]\label{f:prop}
Under the assumptions of Theorem~\ref{f:A},
\begin{equation}\label{f:prop-eq}
 S_j(k_r)-pe_j S_j(k_{r-1})
 =\kappa_j\sum_{t=0}^r p^{r+2t}
          \langle Z_{r-t},\BH_{H_t}\rangle .
\end{equation}
\end{proposition}
\begin{proof}
From the weight covariance of $\delta$ and the slash sum for $\Heck$
we have $\delta\Heck=p\LL\delta$. Divide \eqref{f:errors} by $G$
and apply $\delta$. The resulting recurrence has coefficients
$p\LL,-p^3$ and input $p^{3i}\BH_{H_i}$, also at depth zero if the
earlier terms are set to zero. The sequence $p^uM_u$ satisfies exactly
this homogeneous recurrence with first terms $1,p\LL$. Induction gives
\[
 \BH_{f_{k_r}}=\sum_{t=0}^r p^{3t+r-t}M_{r-t}\BH_{H_t}.
\]
Subtract $pe_j$ times the expansion at $r-1$. Transposing the operators
onto $Y_m$ in \eqref{f:seed-eq} gives \eqref{f:prop-eq} by
Lemma~\ref{f:cyc}, with $M_{-1}=0$ handling $t=r$.
\end{proof}

\section{A contraction of the Millson lift}\label{f:lift}

In \eqref{f:prop-eq} the exponent for the term of depth $i=r-t$ is
$3r-2i$. To recover $2i$ powers of $p$ we construct a modular form whose
coefficient at $d_m p^{2i}$ is proportional to the trace divided by
$d_m p^{2i}$. We will need integrality after precisely this division.

\subsection{The lattice and the external lift formula}

On the space of trace-zero rational matrices take the quadratic form
$\fq(X)=m\det X$ and the pairing
$(X,Y)=\fq(X+Y)-\fq(X)-\fq(Y)=-m\operatorname{tr}(XY)$.
The signature is $(1,2)$. Set
\[
 \begin{gathered}
 L=2\fsl(\Z),\qquad
 L'=\left\{\begin{pmatrix}b/(4m)&a/(2m)\\
                c/(2m)&-b/(4m)\end{pmatrix}:a,b,c\in\Z\right\},\\
 \Gamma=\pm\Gamma(8),\qquad \Gamma'=\pm\Gamma(8m),\qquad
 \mathcal A=L'/L.
 \end{gathered}
\]
Here $\Gamma(N)$ is the principal congruence subgroup of level $N$.
Let $E_{uv}$ be matrix units. In the basis $2\operatorname{diag}(1,-1),2E_{12},2E_{21}$ the
Gram matrix has diagonal $(-8m,0,0)$ and off-diagonal entries $-4m$
in positions $(2,3),(3,2)$ only. Thus $L$ is even, $L'$ is its dual
and $|\mathcal A|=128m^3$. Conjugation by $\SL(\Z)$ preserves $L$
and $L'$. For $g\in\Gamma'$ and $X\in L'$ the matrix $4mX$ is integral,
so $4m(gXg^{-1}-X)$ has entries divisible by $8m$. Thus $\Gamma'$
acts trivially on $\mathcal A$. Write
$\mathcal A=\mathcal A_2\oplus\bigoplus_{\ell\mid m}\mathcal A_\ell$
for the orthogonal primary decomposition. Then $|\mathcal A_2|=128$
and $\Gamma$ acts trivially on $\mathcal A_2$, as the same argument
over $\Z_2$ shows.

For $H\in\Z[h]$, put $F=H/G$. Lemma~\ref{f:params} makes $F$ weakly
holomorphic of weight $-2$ on $\Gamma_0(4)$, hence also on $\Gamma'$.
It belongs to the space $H^+_{-2}$ in \cite{AS}, with $\xi_{-2}F=0$.
These are the lattice, group and input hypotheses in
\cite[Sections 2 and 4]{AS}. Take $N=m$, $k=1$ in that paper,
without a twist. Its Theorem 4.3(2) gives a weakly holomorphic
form $I^M_{\Gamma'}(F)$ of weight $-1/2$ for the lattice Weil
representation. For clarity we record the needed nonconstant terms
of \cite[Sections 5.1, 5.3 and Theorem 5.1]{AS}, using $M$ for a
positive index and $\mu$ for a class in $\mathcal A$.

\begin{itemize}
\item At $M>0$ the coefficient in component $\mu$ is
\begin{equation}\label{f:positive}
 \frac{\sqrt m}{8\pi M}
 \sum_{\substack{X\in\Gamma'\backslash(L+\mu)\\ \fq(X)=M}}
   \frac{R_{-2}F(D_X)}{|\overline{\Gamma'}_X|},\qquad
 R_{-2}=2i\partial_\tau-2/\Dplus\tau=-4\pi\delta .
\end{equation}
Here $D_X$ is the point of the upper half-plane fixed by the fractional
linear action of the matrix $X$, and the bar denotes projective image.
The two signs of the vector occur with relative factor $(-1)^{k+1}=1$.

\item Negative coefficients are supported at $-mt^2$ with rational
$t>0$. Sum over $\Gamma'$-orbits of vectors $X\in L+\mu$ of that norm.
For each such $X$, sum over the two endpoints, described by $Y=X,-X$.
At the endpoint for $Y$ choose $\sigma\in\SL(\Z)$ with
\[
 \sigma^{-1}Y\sigma=
 \begin{pmatrix}t&u\\0&-t\end{pmatrix},
 \qquad F|_{-2}\sigma=\sum_w a_\sigma(w)\exp(2\pi i w\tau).
\]
The contribution for each $w<0$ is
\begin{equation}\label{f:negative}
 -\frac{w}{2\sqrt m\,t^2}\, a_\sigma(w)\,
          \exp\!\left(-2\pi i\,\frac{u w}{2t}\right).
\end{equation}
Indeed the real part of the vertical geodesic in these coordinates
is $-u/(2t)$, and the multiplier is
$(2i\sqrt m\,t)^{-1}(4\pi i t)^{-1}(4\pi w)$.
The projective stabilizer of a split vector is trivial. It fixes two
rational eigenlines and acts on primitive integral generators of both
by signs, which must agree by determinant one.
\end{itemize}
There is no nonholomorphic contribution since $\xi_{-2}F=0$. We will
deduce integrality of the constant term together with all other
coefficients, without using its separate formula.

\subsection{Odd primary factors}

For a form $Q=[a,b,c]$ over a ring of odd characteristic or over $\Z$ set
\[
 X_Q=\begin{pmatrix}-b&-2c\\2a&b\end{pmatrix}.
\]
Then $X_{Q\circ g^{-1}}=gX_Qg^{-1}$ for $\det g=1$, by multiplying the
matrices. Identify $\mathcal A_\ell$ with $\fsl(\F_\ell)$ by
$X\mapsto (2/\ell)X\bmod L$ using integral lifts. The map is injective
and accounts for the order $\ell^3$ of this component.
Its quadratic form is $q_\ell(X)/\ell$ modulo one, with
$q_\ell(X)=4(m/\ell)\det X$ over $\F_\ell$. Define
\[
 \omega_\ell(X_Q)=
 \begin{cases}
  (u/\ell),& Q=uL_1^2\ne0 \text{ for a linear form }L_1,\\
  0,&\text{otherwise}.
 \end{cases}
\]
A change of $L_1$ multiplies $u$ by a square. These functionals are
invariant under conjugation by $\SL(\F_\ell)$. For
$\nu=(\nu_\ell)_{\ell\mid m}$ set $\omega(\nu)=\prod_{\ell\mid m}
\omega_\ell(\nu_\ell)$ and define
\begin{equation}\label{f:contract}
 \Phi_m(H)_{\mu_2}=
 \frac{1}{[\Gamma:\Gamma']}
 \sum_{\nu\in\oplus_{\ell\mid m}\mathcal A_\ell}
    \omega(\nu)\,I^M_{\Gamma'}(F)_{\mu_2+\nu}
 \qquad(\mu_2\in\mathcal A_2).
\end{equation}

\begin{lemma}[Local Fourier transform]\label{f:weil}
The vector $\Phi_m(H)$ is a weakly holomorphic form of weight $-1/2$
with finite-image transformation law on $\mathbb C[\mathcal A_2]$.
All its transformation matrices are integral at every odd place.
\end{lemma}
\begin{proof}
For $\ell\mid m$ put $u=m/\ell$, $\chi=(\cdot/\ell)$,
$\zeta=\exp(2\pi i/\ell)$ and $g_\ell=\sum_t\chi(t)\zeta^t$.
With $b_\ell$ the polarization of $q_\ell$, we prove
\begin{equation}\label{f:gauss}
 \sum_X\omega_\ell(X)\zeta^{-b_\ell(X,Y)}
  =\omega_\ell(Y)\sum_X\zeta^{q_\ell(X)}
  =\omega_\ell(Y)\ell\chi(-4u)g_\ell .
\end{equation}
For the last equality use $\det X_{[a,b,c]}=4ac-b^2$. Summing
$\zeta^{16uac}$ over $a,c$ gives $\ell$ and the sum over $b$ is
$\chi(-4u)g_\ell$ by counting square roots.

For the left side take $Y=X_{[a,b,c]}$. Choose one nonzero representative
$(v,w)$ of each projective line. The nonzero terms correspond uniquely
to forms $\lambda(vX+wY')^2$ with $\lambda\in\F_\ell^\times$, using
$X,Y'$ as polynomial variables. Their pairing with the given matrix is
$16u\lambda(cv^2-bvw+aw^2)$. Summing over $\lambda$ gives
\[
 \chi(-16u)g_\ell
   \sum_{[v:w]\in\mathbb P^1(\F_\ell)}\chi(cv^2-bvw+aw^2).
\]
The projective sum vanishes at the zero form. At rank one it equals
$\ell\omega_\ell(Y)$ because the displayed quadratic form is
$Q(w,-v)$ and only its kernel line contributes zero.
At rank two diagonalize as $A v^2+B w^2$ with $AB\ne0$.
For $w=1$ the sum is $-\chi(A)$, canceling the term at infinity.
Indeed the number of solutions to $y^2=v^2+B/A$ is $\ell-1$
by factoring $(y-v)(y+v)=B/A$. This proves \eqref{f:gauss} since
$\chi(-16u)=\chi(-4u)$.

In the convention of \cite[Section 2]{AS} the translation generator
multiplies the $\mu$ coordinate by $\exp(2\pi i\fq(\mu))$ and inversion
uses kernel $\exp(-2\pi i(\mu,\nu))$ with multiplier
$\sqrt i/\sqrt{|\mathcal A|}$. Translation on the odd support is
trivial, and \eqref{f:gauss} contracts the odd Fourier factors to
$\prod_{\ell\mid m}\ell\chi_\ell(-4m/\ell)g_\ell$.
Here $\chi_\ell$ denotes the character at $\ell$.
The identity $g_\ell^2=\chi_\ell(-1)\ell$ follows from
$\overline{g_\ell}=\chi_\ell(-1)g_\ell$ and
$|g_\ell|^2=\ell$ by character orthogonality. Thus after contraction
the inversion multiplier is a root of unity divided by $\sqrt{128}$.
Both generators and their inverses have entries integral at every odd
place.

For finiteness, either the full or the contracted matrices normalize
the finite group on the corresponding group algebra generated by
translations of basis indices, multiplications by characters and scalar
roots of unity of sufficiently divisible fixed order. The Fourier
matrix exchanges translations and characters, and conjugating a translation
by the quadratic diagonal matrix adds a character and a scalar. The
centralizer is scalar because the characters separate indices and
translations act transitively. The generator determinants are roots
of unity, since the diagonal has finite order and the square of a
normalized Fourier transform is reflection. Thus the subgroup of
scalar matrices in the image is finite, as is the quotient acting by
automorphisms of the finite group. This proves finiteness for both
representations.
\end{proof}

\section{Descent and integrality}\label{f:denom}

The denominator in \eqref{f:contract} can be divisible by a prime under
consideration. The following descent takes place in characteristic zero,
before any reduction.

\begin{lemma}[Descent and principal parts]\label{f:poles}
For nonzero indices in \eqref{f:contract}, one may replace the
$\Gamma'$-orbits in \eqref{f:positive} and \eqref{f:negative} by
$\Gamma$-orbits, retaining the odd weights and deleting
$1/[\Gamma:\Gamma']$. Every negative coefficient of $\Phi_m(H)$
is integral at all odd places.
\end{lemma}
\begin{proof}
The group $\Gamma$ preserves the two-primary component, the odd weight
and $F$. A $\Gamma$-orbit of a positive-norm vector with projective
stabilizer $B$ splits into smaller orbits indexed by
$\overline{\Gamma'}\backslash\overline\Gamma/B$.
Each double coset represented by $g$ accounts for
$|B|/|B\cap g^{-1}\overline{\Gamma'}g|$ left cosets of
$\overline{\Gamma'}$. Dividing the sum by $|B|$ proves that the sum
of reciprocal stabilizer orders is $[\Gamma:\Gamma']/|B|$.
For the split vectors the stabilizers are trivial. The endpoint
expressions are invariant as well. Replacing $\sigma$ by
$\sigma\left(\begin{smallmatrix}1&n\\0&1\end{smallmatrix}\right)$
changes $-u/(2t)$ by $-n$ and multiplies $a_\sigma(w)$ by
$\exp(2\pi i n w)$. These changes cancel. Integral representatives
of the same cusp differ, after group action, by just such a translation
and possibly a sign. The widths of $\Gamma',\Gamma$ are $8m,8$
at every cusp by normality. The frequencies of $F$ at width $8m$
already belong to $\frac18\Z$ since $F$ is modular on $\Gamma$.
Consequently changing the width only relabels nonzero coefficients.

Fix a $\Gamma$-cusp, its integral representative $\sigma$, a two-primary
component and the endpoint for $Y=X$. In cusp coordinates we may sum
over upper triangular matrices with diagonal $t,-t$ up to the stabilizer
of infinity, which is generated projectively by translation of width
$W=8$. Indeed the eigenline for $t$ determines the chosen endpoint,
so two such representatives are equivalent precisely under this
stabilizer. The transformed two-primary component is fixed and the odd
weights are unchanged. Since $4mt\in\Z$ and the odd projection at
$\ell\mid m$ must be nilpotent, $\ell\mid4mt$ for each such $\ell$.
To see this, the local matrix is obtained by multiplying the triangular
matrix by $\ell/2$ and reducing over $\Z_\ell$ modulo $\ell$. Its
diagonal must vanish. As $m$ is squarefree we have $4t\in\Z$.

We also have $2mu\in\Z$. Fixing $u$ modulo $2\Z_2$ leaves one class for
$2mu$ modulo four. Choose $u_0\in\frac12\Z$ in that class, possible as
$m$ is odd. Translation changes $u$ by $2tW$ up to sign, so for
compatible two-primary data we obtain exactly
\[
 u=u_0+2j/m,\qquad j\bmod mL_t,\qquad L_t=8t\in\Z_{>0}.
\]
If the diagonal or lower entry is incompatible, the sum is empty.
At $\ell\mid m$ the upper entry of the local matrix is
$j/(m/\ell)$ modulo $\ell$ and all other entries vanish.
The corresponding form is $[0,0,-j/(2(m/\ell))]$.
The odd weight is therefore a constant sign times $(j/m)$,
including zero at nonunits.

For $w=k/W<0$, the sum of phases in \eqref{f:negative} is, up to
the fixed sign and a root of unity,
\begin{equation}\label{f:phases}
 \sum_{j\bmod mL_t}(j/m)\exp\!\left(\frac{-2\pi i jk}{mL_t}\right)
 =\begin{cases}
 L_t(-l/m)\tau_m & k=L_t l,\\
 0 & L_t\nmid k,
 \end{cases}
\end{equation}
where $\tau_m=\sum_{a\bmod m}(a/m)\exp(2\pi i a/m)$.
Writing $j=a+mv$ first gives a sum over $v$ of length $L_t$.
When it survives, the remaining sum follows by rescaling for $l$ a unit.
For a nonunit, the Chinese remainder theorem splits off a complete
character sum at a prime dividing $l$ and $m$, giving zero. This proof
does not assume that $L_t$ is a unit modulo $m$. The same factorization
into prime Gauss sums gives $\tau_m^2=(-1/m)m$.

In the surviving case $w=t l$. The multiplier in \eqref{f:negative}
times the right side of \eqref{f:phases} becomes
\[
 -4l(-l/m)\tau_m/\sqrt m .
\]
This is an algebraic integer, and $a_\sigma(w)$ is integral at odd places
by \eqref{f:cusp}. To sum the endpoints with $Y=-X$ change variables
$X\mapsto-X$. The two-primary component changes sign and the odd weight
is multiplied by $(-1/m)$, so exactly the same bound applies.
\end{proof}

\begin{lemma}[Integral coefficients]\label{f:int}
The coefficients of $\Phi_m(H)$ belong to a number field and are
integral at every odd place of that field.
\end{lemma}
\begin{proof}
First consider the uncontracted lift $I=I^M_{\Gamma'}(F)$.
Its negative coefficients are algebraic by \eqref{f:negative} and the
algebraic cusp expansions, even before the phase sums. There are only
finitely many such coefficients by weak holomorphy. Put
$\Delta=q\prod_{n\ge1}(1-q^n)^{24}$ and choose $b$ such that $\Delta^b I$
is holomorphic. McGraw's integral basis theorem \cite{M} for the Weil
representation of an even integral lattice applies to $L$ and weight
$12b-1/2$. Let $f_1,\ldots,f_s$ be such an integral Fourier basis.

The map taking $\sum c_j f_j/\Delta^b$ to its strictly negative
coefficients is injective. Its kernel consists of holomorphic forms
of weight $-1/2$. Restricting to the kernel of the finite image in
Lemma~\ref{f:weil} and taking fourth powers gives scalar forms of weight
$-2$ on a finite-index subgroup, holomorphic at every cusp. Such forms
vanish, for the product over the finitely many translates of a nonzero
one would give a nonzero holomorphic form of negative weight at level one.
Since $\Delta^{-b}$ has integral Laurent coefficients, the matrix of the
map is integral. A nonsingular minor of size $s$ expresses the coordinates
of $I$ as algebraic numbers in a fixed number field. Thus all its
coefficients have bounded denominators. The same property holds for
\eqref{f:contract}, which uses a fixed finite sum and a fixed denominator.

Enlarge this field to contain the representation matrices and fix an odd
place with uniformizer $\pi_0$. Choose the least $a\ge0$ such that
$V=\pi_0^a\Phi_m(H)$ has integral coefficients there. Suppose $a>0$.
A component $v$ has nonzero reduction. By Lemmas~\ref{f:weil}
and~\ref{f:poles}, all modular transforms of $v$ have integral expansions
and their negative coefficients reduce to zero. Indeed each is a linear
combination of components of $V$ with integral coefficients.

The fourth power $v^4$ has a finite orbit under the ordinary weight
$-2$ slash action of $\SL(\Z)$, since fourth powers eliminate the
metaplectic sign. Let $B_j$ be the $j$th elementary symmetric polynomial
of that orbit, $j>0$. It is weakly holomorphic of weight $-2j$ on the
full modular group. The expansions in a common fractional power of $q$
are integral, and $B_j$ has only integral exponents by translation
invariance. Its reduction has no negative terms.

Choose $b$ large enough that $\Delta^b B_j$ is holomorphic of weight
$K=12b-2j\ge0$. Its reduction vanishes through exponent $b-1$,
whereas $K/12<b$. To justify the resulting vanishing also at three,
a level-one basis consists of
\[
 \Delta^uE_4^v E_6^w,\qquad 12u+4v+6w=K,\quad
 u,v\ge0,\qquad w=0,1.
\]
Here $E_4,E_6$ have normalized integral Fourier expansions.
One can obtain this basis by subtracting the constant coefficient
times $E_4^vE_6^w$ and dividing the cusp remainder by $\Delta$ at each
stage. The only missing nonnegative even weight is two, where the space
is zero by the level-one valence formula. Distinct leading terms $q^u$
with coefficient one give independence and make subtraction valid over
the valuation ring. Every $u$ is less than $b$, so all coordinates
reduce to zero. Since $\Delta$ has leading coefficient one, $B_j$
reduces to zero as well.

Finally choose $j$ to be the number of orbit elements with nonzero
reduction. At least $v^4$ is among them. In the reduction of $B_j$ only
their product survives, and that product is nonzero in the integral
domain of Laurent series over the residue field. The contradiction
forces $a=0$. This argument includes the constant term and places above
three and five.
\end{proof}

\section{The positive coefficient and the main congruences}\label{f:finish}

\begin{proposition}[Normalized trace]\label{f:coef}
Let $\hstar=E_{12}/2$ in $\mathcal A_2$, viewed as the class of
the indicated matrix in the discriminant group. For $i\ge0$,
$H\in\Z[h]$ and $M=d_m p^{2i}$ we have
\begin{equation}\label{f:coef-eq}
 [q^M]\Phi_m(H)_{\hstar}
       =-\frac{\kappa_j}{M}\langle Z_i,\BH_H\rangle .
\end{equation}
\end{proposition}

\begin{proof}
Write a vector of $L'$ as $X=X_Q/(4m)$. All triples of integers
$a,b,c$ occur, and
\[
 \fq(X)=\frac{4ac-b^2}{16m}.
\]
Hence norm $M$ means $b^2-4ac=D_i$. The fixed point equation for $X$
is $a\tau^2+b\tau+c=0$, so $D_X$ equals the CM point of the positive
form among $Q,-Q$. The two-primary condition is
$X-\hstar\in 2\fsl(\Z_2)$, equivalently
\[
 4\mid a,\qquad 8\mid b,\qquad c\equiv-m\equiv1\pmod4.
\]
These are exactly the marking together with the choice of one of the
two orientations. In particular there is one vector sign per marked
positive form, even though both signs in \eqref{f:positive} enter
with the same multiplier.

For $g=\left(\begin{smallmatrix}u&v\\w&t\end{smallmatrix}\right)
\in\Gamma_0(4)$ the entries of $gE_{12}g^{-1}$ are
$-uw,u^2,-w^2,uw$ in row order. They agree modulo four with those of
$E_{12}$, so $\hstar$ is fixed. The odd weights are also conjugation
invariant. The index $[\Gamma_0(4):\Gamma]$ is $32$. Indeed
$|\SL(\Z/8\Z)|=6\cdot 8^2=384$ since each lift modulo two to the next
power has a trace-zero kernel of size eight. The index of
$\Gamma_0(4)$ in $\SL(\Z)$ is the number of lines over $\Z/4\Z$,
namely $(16-4)/2=6$, and $\pm I$ gives a further divisor two.
The projective stabilizers of our CM points are trivial as in
Lemma~\ref{f:cyc}. After descent to $\Gamma$ in Lemma~\ref{f:poles},
each marked class therefore occurs with multiplicity 32.

The local representative of $X$ over $\F_\ell$ is
$X_Q/(8(m/\ell))$, found by multiplying $X$ by $\ell/2$.
For a positive form $Q$ primitive at the divisors of $m$, its odd
weight before selection of the vector sign is consequently
\[
 \epsilon_m\prod_{\ell\mid m}(v/\ell),\qquad
 \epsilon_m=\prod_{\ell\mid m}\leg{8(m/\ell)}{\ell}.
\]
Explicitly $\epsilon_3=(8/3)=-1$ and
$\epsilon_{15}=(40/3)(24/5)=1$. If the positive form has $c\equiv3$
modulo four, it is the negative vector that is selected, multiplying
the weight by $(-1/m)=-1$. This supplies exactly $(-4/c)$ for the
positive form, giving $\epsilon_m\eta_m(Q)$ in both cases.
A form imprimitive at a divisor of $m$ gives a zero local matrix and
contributes zero. Content elsewhere is retained, just as in $Z_i$.

Finally insert $R_{-2}F=-4\pi\BH_H$ in \eqref{f:positive}.
The multiplier of $\langle Z_i,\BH_H\rangle$ is
\[
 32\epsilon_m\,\frac{\sqrt m}{8\pi M}(-4\pi)
      =-\frac{16\epsilon_m\sqrt m}{M}=-\frac{\kappa_j}{M}.
\]
This proves \eqref{f:coef-eq}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{f:A}]
Apply Proposition~\ref{f:coef} to each term of
Proposition~\ref{f:prop} with $i=r-t$. Since
$p^{r+2t}d_m p^{2(r-t)}=d_m p^{3r}$, we obtain the identity
\begin{equation}\label{f:answer}
 \frac{S_j(k_r)-pe_jS_j(k_{r-1})}{p^{3r}}
   =-d_m\sum_{t=0}^r
       [q^{d_m p^{2(r-t)}}]\Phi_m(H_t)_{\hstar}.
\end{equation}
All $H_t$ are integral by Lemma~\ref{f:hecke}. The finitely many
coefficients on the right are integral at every odd place by
Lemma~\ref{f:int}. Passing to a common number field and a place over
$p$ proves that the rational number on the left belongs to
$d_m\Z_p$. For $p=5$, $j=1$, we have $e_1=0$ and $d_m=5$.
This proves both assertions of Theorem~\ref{f:A}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{f:B}]
Take $k_0=1$. The choices $b_i=0$ give $k_i=p^i$.
The choices $b_i=(p-1)/2$ give
$k_i=p(p^{i-1}+1)/2-(p-1)/2=(p^i+1)/2$ inductively.
Using $S_1(1)=10$, $S_2(1)=2$ at the first full step proves the
remaining assertions of Corollary~\ref{f:B}.
\end{proof}

\section{Consequences, examples and limitations}\label{f:examples}

For $e_j\ne0$ and any infinite sequence of admissible digits put
$T_r=(pe_j)^{-r}S_j(k_r)$. Theorem~\ref{f:A} gives
\[
 T_r-T_{r-1}\in p^{2r}\Z_p,\qquad
 T_\infty-T_r\in p^{2r+2}\Z_p,\qquad T_\infty=\lim_{s\to\infty}T_s .
\]
The second inclusion follows by summing the convergent tail in the
complete ring $\Z_p$. In particular, if $v_p(S_j(k_0))<2$, then
$v_p(S_j(k_r))=r+v_p(S_j(k_0))$ for all $r$, since the normalized terms
are constant modulo $p^2$. For $k_0=1$ this gives valuation exactly
$r$ for $S_2$ at every odd prime and for $S_1$ at every odd prime
other than five.

Several small computations distinguish the scopes of the assertions.
\begin{itemize}
\item At $i=0$, $H=1$, the initial trace and \eqref{f:coef-eq}
give $[q^5]\Phi_3(1)_{\hstar}=-10/5=-2$ and
$[q]\Phi_{15}(1)_{\hstar}=-2$. This is a check on the constants
in the two trace identities.
\item At $p=11$ the discriminant character is $-1$ and both values
of $\epsilon$ in Lemma~\ref{f:cyc} are $+1$.
There are $4\cdot12=48$ primitive points at depth one and
$48\cdot11=528$ at depth two. The full cycle at depth two has
$528+48+4=580$ terms before signs are summed. Keeping only primitive
forms would change the trace.
\item For $p=3$, $k_0=1$, $(b_1,b_2)=(1,0)$ the lengths are $1,2,6$.
Using \eqref{f:sums} and $e_1=1$, $e_2=-1$, the residues modulo
$3^7=2187$ are
\[
\begin{array}{c|r|r|r}
 j&S_j(2)&S_j(6)&S_j(6)-3e_j S_j(2)\\\hline
 1&1380&495&729\\
 2&1803&423&1458
\end{array}
\]
For example the central binomial coefficients to cube are
$1,2,6,20,70,252$, and the needed multiples of eight of either sequence
obey $u_{8(n+2)}=47u_{8(n+1)}-u_{8n}$ with $F_8=21$, $L_8=47$.
Both differences have valuation exactly six. Taking the inadmissible
digit $b_1=2$ instead gives $k_1=1$ and differences $-20,8$, neither
divisible by three.
\item For $p=5$ the path $1,4$ has $S_1(4)\equiv1250\bmod3125$,
of valuation four. Thus the extra factor at five cannot be increased
uniformly over all paths. For the half lengths, direct evaluation gives
$S_1(3)\equiv5^5\bmod5^6$ and $S_1(13)\equiv5^9\bmod5^{10}$.
The proposed identity
$v_5(S_1((5^r+1)/2))=4r+1$ at every depth remains open here.
\end{itemize}
The two examples of equality concern the uniform bounds over the stated
family. They do not determine the best exponent for each fixed endpoint
rule. The proof uses the cube of the central binomial coefficient in
the weight two parametrization. It provides no assertion for the
higher-order truncations in \cite[(9)--(10)]{Z}.

\section{Code and reproducibility}
The companion software for both papers is entitled
\emph{Verification code for Fibonacci, Lucas and weighted Ap\'ery
supercongruences (S1, S2, S5 and S6)}.
\par\noindent Zenodo, \href{https://doi.org/10.5281/zenodo.25681031}{doi:10.5281/zenodo.25681031}.

The tests in
Lemma~\ref{f:mod} are implemented by \texttt{modular.py}. They use
integer arithmetic through order 80. The pole bounds and choice of
branches in that lemma are essential to the conclusion. The file
\texttt{cm.py} checks the algebraic data of Lemmas~\ref{f:cm}
and~\ref{f:seed} in exact radicals. The file \texttt{local.py}
enumerates the two small finite fields as an independent check of
\eqref{f:gauss}. The programs \texttt{classes.py} and \texttt{direct.py}
enumerate class counts and test finite congruences. These latter
experiments illustrate the statements and have no role in the proof at
arbitrary depth. The accompanying records describe the execution
environment and finite ranges.

\section*{Provenance statement}
This research manuscript builds on the first author's working
draft on complex multiplication traces.
OpenAI's ChatGPT and Codex agents assisted with the mathematical review,
development of the arguments, preparation of the English text,
literature searches, programming and computational checks. The
accompanying records distinguish exact calculations from numerical
tests. These checks do not constitute a formal verification of the proofs.

\end{document}